\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm,headheight=14pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,microtype,xcolor,fancyhdr}
\usepackage[colorlinks=true,allcolors=teal]{hyperref}
\hypersetup{pdftitle={Exact period recovery from moving windows under polynomial amplitude distortions},pdfauthor={Etsuo Kato}}
\definecolor{navy}{HTML}{143452}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\ii}{\mathrm i}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\Int}{int}
\newcommand{\shorttitle}{Exact period recovery from moving windows}
\author{Etsuo Kato}
\date{28 December 2026}

\newcommand{\Per}{\operatorname{Per}}
\newcommand{\Z}{\mathbb Z}
\title{\color{navy}Exact period recovery from moving windows\\under polynomial amplitude distortions}
\begin{document}
\maketitle
\begin{abstract}
We study the period group of a phase-indexed moving window modulo positive rescaling by exponentials of polynomials of degree at most $m$. Under a support condition the output periods are exactly those of the input divided by its sampling-orbit maximum. This yields a mesh criterion, a classification of finite step lists for nonvanishing inputs, a divided-difference formula for the shortest window, and parameter-free definability of the least period from asymptotically modulated signals with zero intervals. For zero sets with empty interior, two incommensurable steps suffice with $m+2$ samples each for an everywhere-defined complete invariant. We apply the one-deletion grid bound to construct a rational normalization on $m+3$ entries when each such window has at most one zero. We characterize equality in a sharp total variation bound for moment-normalized windows. All period statements concern observations at all phases.
\end{abstract}

\section{Windows and identifiability}
Let $P:\R\to\R$ be continuous and nonconstant with least positive period $T$. Fix an integer $m\ge0$, a step $h>0$ and a window
\[
 p(t)=(P(t+jh))_{j=0}^N .
\]
Two vectors are equivalent if $y_j=e^{Q(j)}x_j$ for a real polynomial $Q$ of degree at most $m$. Equivalence preserves signs and zeros. A complete invariant identifies precisely the equivalent vectors on its domain. Given such an invariant $I$ defined on all windows, write $U(t)=I(p(t))$ and $\Per(U)=\{s:U(t+s)=U(t)\text{ for all }t\}$. The comparison uses the moving function $U$ at every phase, not one finite observation.

Call $\{t+jh:j\in\Z\}$ the sampling orbit of $t$ and put $M_h(t)=\sup_{j\in\Z}|P(t+jh)|$. It is $h$- and $T$-periodic and has modulus of continuity bounded by that of $P$.

\begin{theorem}\label{main}
Assume that for every $t\in\R$ the overlap $(P(t+jh))_{j=1}^N$ contains at least $m+1$ nonzero entries. Then $M_h>0$, $N\ge m+1$, and $s\in\Per(U)$ if and only if for each $t$ there exists $c_t>0$ with
\[
 P(t+s+jh)=c_tP(t+jh)\quad(j\in\Z).
\]
Equivalently,
\[
 \boxed{\Per(U)=\Per(P/M_h).}
\]
In particular $\Per(U)=T\Z$ if $h/T$ is irrational, or if
\begin{equation}\label{mesh}
 \omega_P(h/2)<\min_{T/3\le s\le2T/3}\|P(\cdot+s)-P\|_\infty ,
\end{equation}
where $\omega_P(h)=\sup_{|u-v|\le h}|P(u)-P(v)|$.
\end{theorem}
The right side of \eqref{mesh} is positive by compactness and minimality. For every sufficiently small $h$ the overlap condition holds for all sufficiently large $N$: fix a nonvanishing interval of length $\ell<T$ and take $0<h<\ell$. A sufficiently long sampling span contains $m+1$ disjoint period translates of this interval, each hit by a sample. This allows rational steps even when $T$ is rational.

\paragraph{Related work.} Rupniewski \cite{R} recovers periods under embedding and sampling hypotheses from a curve of raw sample trains. Here the phase parameter is retained but each window can be rescaled independently. In the setting of expansions of the real field (see e.g.\ \cite{H}), Kato \cite[Propositions 4.1 and 4.2]{C} already recovers the actual periods for locally uniform positive finite translation-ratio limits, or for positive signals with appropriate log-difference limits at all real steps. With zeros and only rational steps, \cite[Theorem 4.3]{C} obtains the integers from a nonconstant normalized vector. Its periods could a priori include extra shifts. Proposition~\ref{fourier} gives an exact frequency test for nowhere-zero signals at rational step ratios. Corollary~\ref{two} shows how two steps remove extra periods even when the zero set is nonempty with empty interior.

\section{Gluing the local rescalings}
\begin{proof}[Proof of Theorem~\ref{main}]
For $s\in\Per(U)$ completeness supplies polynomials $Q_t$ with
$P(t+s+jh)=e^{Q_t(j)}P(t+jh)$ on each window. On the overlap we have $Q_t(j)=Q_{t+h}(j-1)$ at $m+1$ or more distinct nonzero sites. These polynomials coincide identically. Iterating the identity in both directions extends the original equation to every integer $j$.

Choose an index $j_0$ with $P(t+j_0h)\ne0$. There are positive integers $l_i\to\infty$ with $l_i h$ tending to zero modulo $T$, by periodicity of a rational rotation or recurrence of an irrational one. At $j=j_0+l_i$ the ratio tends to $P(t+s+j_0h)/P(t+j_0h)>0$ by continuity and support and sign preservation. Hence $Q_t$ is constant. Conversely, constants suffice. Taking suprema gives $M_h(t+s)=c_t M_h(t)$, and $M_h>0$ by hypothesis. In the other direction, a period of $P/M_h$ gives proportionality with $c_t=M_h(t+s)/M_h(t)$ by $h$-periodicity.

For irrational $h/T$, density gives $M_h\equiv M=\|P\|_\infty$. In general each orbit comes within $h/2$ of a maximizer of $|P|$, so $M-\omega_P(h/2)\le M_h\le M$. For every $s\in\Per(U)$ and $t\in\R$,
\begin{equation}\label{shiftbound}
 |P(t+s)-P(t)|=|(P/M_h)(t)|\,|M_h(t+s)-M_h(t)|\le\omega_P(h/2).
\end{equation}
The group $\Per(U)$ contains $T\Z$. If larger, it contains a representative in $(0,T/2]$ up to sign and reduction modulo $T$. Its first multiple reaching $T/3$ is at most $2T/3$, contradicting \eqref{mesh}.
\end{proof}

\paragraph{Sharpness of the mesh criterion.}
Take $N\ge m+1$, $T=h=1$ and $P=1+B$, where $B$ is a continuous periodic triangular bump of height one supported modulo one on an arc of length less than $1/3$, with a unique peak per period. Every window is a positive multiple of the all-ones vector, so $\Per(U)=\R$ although $\Per(P)=\Z$. For every $s\in[1/3,2/3]$ the bump and its translate have disjoint supports, so the shift norm equals one. Since $\omega_P(1/2)=1$ as well, replacing $<$ by $\le$ in \eqref{mesh} would give a false conclusion.

The intermediate estimate \eqref{shiftbound} is also sharp for arbitrarily small $h/T$. Fix odd $q\ge3$, $T=1$, $h=1/q$, and
\[
 P(t)=(1+\epsilon\cos(2\pi q t))(1+\kappa\cos(4\pi t)),\quad 0<\epsilon,\kappa<1 .
\]
The nonzero frequencies $q$ and $2$ are coprime, so the least period is one. The first factor is constant on each orbit, giving output period $1/2$. At $t=0$ the shift difference in absolute value equals $2\epsilon(1+\kappa)$. In particular, as $\kappa\downarrow0$, both the shift norm and $\omega_P(h/2)$ tend to $2\epsilon$ by uniform convergence.

\begin{cor}[Zeros with empty interior]\label{dense}
If the zero set has empty interior, $N=m+1$ suffices for irrational $h/T$. For $h/T=a/q$ in lowest terms and $P(t)=\sum_{|k|\le K}c_k e^{2\pi\ii kt/T}$, the same length suffices if $q>2K$.
\end{cor}
\begin{proof}
By Baire's theorem a dense set of starting points avoids all zeros along the entire orbit. For an output period the gluing and recurrence argument works on each such orbit. In the irrational case one orbit gives $P(\cdot+s)=c_t P$ by density. In the rational case the difference vanishes at $q$ distinct phases, hence identically by the polynomial root bound after multiplying by $e^{2\pi\ii Kt/T}$. Norms give $c_t=1$.
\end{proof}

\begin{cor}[Shortest windows without zeros]
For a nowhere-zero $P$ and irrational $h/T$, $m+2$ entries suffice and are necessary among complete invariants of the stated window action.
\end{cor}
\begin{proof}
Take $N=m+1$ in Theorem~\ref{main}. On at most $m+1$ entries every log-ratio between same-sign windows is interpolated by a polynomial of degree at most $m$. Continuity fixes the sign globally, so the output has period group $\R$.
\end{proof}

\begin{prop}[Finite lists of steps]\label{list}
For $N\ge m+1$, a nonempty finite list of positive steps preserves the period group jointly for every nowhere-zero input of arbitrary period if and only if two steps have irrational ratio.
\end{prop}
\begin{proof}
At least one of such a pair has irrational ratio to $T$. This direction also holds under Corollary~\ref{dense}, or with zero intervals if both overlaps meet Theorem~\ref{main}. For the converse, given a commensurable list write each step as an integral multiple of $d>0$. Take $T=qd$ for an integer $q\ge2$ and set
\[
 P(t)=\exp\{\cos(2\pi qt/T)+\cos(2\pi(q+1)t/T)\}.
\]
The frequencies are coprime, yet the first term in the exponent is constant on every orbit. Thus $T/(q+1)$ survives as an extra period for every length.
\end{proof}

\begin{prop}[Rational steps]\label{fourier}
Suppose $N\ge m+1$, $P$ is nowhere zero and $h/T=a/q$ in lowest terms. Put $g=\log|P|$ and write $\widehat g(n)$ for its Fourier coefficients in $t/T$. Then
\[
 E_q=\{n>0:\widehat g(n)\ne0,\ q\nmid n\},\qquad
 \Per(U)=\begin{cases}(T/\gcd E_q)\Z&\text{if }E_q\ne\varnothing,\\
 \R&\text{if }E_q=\varnothing.\end{cases}
\]
\end{prop}
\begin{proof}
Subtract $q^{-1}\sum_{j=0}^{q-1}g(t+jh)$ from $g(t)$. The residual has period $s$ exactly when $g(t+s)-g(t)$ is constant on each orbit. Since the sign is fixed, Theorem~\ref{main} identifies this condition with $s\in\Per(U)$. The subtraction removes precisely the frequencies divisible by $q$. By Fourier uniqueness, it is necessary and sufficient that $ns/T\in\Z$ for every $n\in E_q$, yielding the formula. \end{proof}
In the example of Proposition~\ref{list} the single step $T/q$ therefore gives least output period $T/(q+1)$.

\begin{cor}[Two steps with zeros]\label{two}
Suppose the zero set of $P$ has empty interior and $h_1/h_2$ is irrational. For $N=m+1$ and complete invariants defined on all windows, the outputs satisfy
\[
 \Per(U_1)\cap\Per(U_2)=T\Z .
\]
\end{cor}
\begin{proof}
At least one of $h_1/T,h_2/T$ is irrational, so Corollary~\ref{dense} applies to that step. Both groups contain $T\Z$. Corollary~\ref{all} below supplies everywhere-defined semialgebraic invariants.
\end{proof}

\section{A signed representative and its field language}\label{signed}
The representative and the common-target construction below are recalled from \cite[proof of Theorem 4.3]{C}. We record completeness explicitly. Take $N\ge1$. Nonempty interior in $\R^m$ requires $N\ge m$. For $m=0$ use $x/\|x\|_2$ on nonzero vectors, with no moment constraints. For $m\ge1$ proceed as follows. Define the feature vectors $v_j=((j/N),\ldots,(j/N)^m)$ and fix a rational vector $\mu$ interior to the convex hull of $v_j$ for $j$ in the support of the input $x$. Minimize
\[
 \sum_j x_j^2 e^{\eta\cdot(v_j-\mu)}\quad (\eta\in\R^m).
\]
The Hessian is positive definite. A ball about zero lies in the hull of the supported $v_j-\mu$, so some supported exponent grows at least linearly in $\|\eta\|$. The objective is coercive. At the unique minimizer we define the signed representative by
\[
 \Phi(x)_j=\frac{x_j e^{\eta\cdot v_j/2}}
 {(\sum_i x_i^2 e^{\eta\cdot v_i})^{1/2}} .
\]
Its squares have mean feature $\mu$. The implicit function theorem applied to the gradient gives continuity including at allowed zero coordinates. A polynomial rescaling is absorbed by changing $\eta$ and the common scale. Conversely, equality of representatives gives the required polynomial rescaling by division of the two positive multipliers, also valid at zero coordinates. This proves completeness.

Equivalently, the graph on this domain is specified by
\[
 y_j=b_0x_j\prod_{\ell=1}^m b_\ell^{j^\ell},\qquad b_0,\ldots,b_m>0,
 \qquad\sum_j y_j^2=1,\quad\sum_j y_j^2v_j=\mu .
\]
The interior condition can be imposed by positive convex weights on the support and full affine rank. The domain is open since existing nonzero sites persist locally. The unique multipliers have $b_\ell=\exp(\eta_\ell/(2N^\ell))$ for $\ell\ge1$ and $b_0$ fixed by normalization. Only ordered field operations occur in the graph description.

\paragraph{Common target.}
Choose $m+1$ distinct rational points inside $(0,1)$ and take the barycenter of their moment vectors. Affine independence gives a rational target strictly inside this simplex, a property stable under small perturbations of the nodes. If $h$ is smaller than the length of a fixed nonvanishing interval, every block of sufficiently many consecutive indices hits a translate of the interval, uniformly in phase. For sufficiently large $N$, each chosen node thus has a supported $j/N$ arbitrarily close to it at every phase. This gives one target on all windows and also permits the overlap condition.

\paragraph{Testing window lengths.}
For fixed $N$, list the finitely many realized supports $S$. A common rational target exists exactly when the interiors of their feature hulls intersect (use the empty hull for empty support). This is a strict linear feasibility test after checking full affine rank, and rational points are dense in the open intersection. The first feasible $N\ge1$ gives the shortest window for this construction given the support lists. For the overlap test alone, the least $N$ is the supremum over phases of the index of the $(m+1)$st nonzero sample counting from index one, allowing infinity. Neither condition is necessary for arbitrary complete invariants. For example, a single nonempty proper closed arc of zeros already forces every period to lie in $T\Z$ by its stabilizer, even from the sign of one sample.

\begin{prop}[Shortest window for a given signal]\label{short}
Let $H$ be the period group of $\operatorname{sgn}P$ (including zero). For each $s\in H\setminus T\Z$ put $g_s(t)=\log|P(t+s)/P(t)|$ on the nonzero set. Let $\ell_s$ be the least span $j_{m+1}-j_0$ among increasing integer tuples with some phase $t$ for which all $P(t+j_i h)\ne0$ and
\[
 \sum_{i=0}^{m+1}\frac{g_s(t+j_i h)}{\prod_{r\ne i}(j_i-j_r)}\ne0.
\]
Use infinity if no witness exists. The least number of entries for exact recovery by a complete invariant is $1+\sup_s \ell_s$, taking the empty supremum as zero. An infinite supremum means no finite window suffices. \end{prop}
\begin{proof}
Outside $H$ one site detects the discrepancy. Inside $H$ a window rules out $s$ precisely when the supported log-ratios fail degree-$m$ interpolation. This is witnessed by a nonzero divided difference on $m+2$ sites, by interpolating the first $m+1$ and testing each remaining value. Translating the phase puts the first witness site at index zero. \end{proof}
This criterion still quantifies over phases and depends on amplitudes.

For example, take two identical continuous bumps positive on the interiors of their supports, with disjoint closed supports of equal length less than $T/2$, centered half a period apart on the circle, and multiply the second by two. The sign has extra period $T/2$, so one entry fails. Reversing the sign of the second bump makes one entry sufficient with the same zero set. Both signals have least period $T$ since the only possible extra shift preserving the supports modulo $T$ is $T/2$.

\begin{prop}[General log-amplitude spaces]
On the positive orthant, the action $x\mapsto e^v x$ (coordinatewise) of a linear subspace $V\subseteq\R^n$ admits a semialgebraic complete invariant with values in a finite-dimensional real space (real parameters allowed) if and only if $V$ has a rational basis.
\end{prop}
\begin{proof}
For the monomial viewpoint see also \cite{G}. For rational $V$ take Laurent monomials from an integral basis of the real vector space $V^\perp$ (clear denominators in a rational basis). Equality is tested by taking logarithms in the proof. Conversely, the fiber through the all-ones vector is $\exp V$, hence semialgebraic. Choose $d=\dim V$ coordinate projections giving an isomorphism $V\to\R^d$. Each remaining coordinate of $\exp V$ is a product of real powers of the selected coordinates. Setting all but one equal to one shows each power $t^\alpha$ is semialgebraic on $t>0$. Its graph has empty interior and lies in the zero set of a nonzero polynomial: in a finite sign description some nonzero polynomial must vanish at every graph point, so take their product. For irrational $\alpha$ the exponents $i+j\alpha$ are distinct, and distinct powers are linearly independent by comparison at infinity. Thus every coefficient is rational. The zero-dimensional case is immediate.
\end{proof}

\begin{cor}[All supports]\label{all}
For each $N\ge0$ the polynomial action admits a parameter-free semialgebraic complete invariant on all of $\R^{N+1}$.
\end{cor}
\begin{proof}
Record the sign vector, hence the support $S$. On nonempty $S$ apply the preceding Laurent monomials to the absolute values, since the restricted polynomial space is spanned by rational evaluation vectors. Pad the lists with zeros to a common length, using only zeros for empty support. There are finitely many cases.
\end{proof}

This construction applies in Corollary~\ref{dense} and Proposition~\ref{short}. No complete invariant into a Euclidean space on all windows can be continuous at the origin, since $I(\lambda x)=I(x)$ for every $\lambda>0$. Even for $m=1$, $N=2$, an irrational step ratio and $P(t)=\sin(2\pi t/T)$, the supports $\{0,1\}$ and $\{1,2\}$ both occur. Their feature intervals have disjoint interiors. Thus three samples suffice for exact identification, yet no common interior target exists for $\Phi$. Since no two samples of this sine wave can vanish together at an irrational step ratio, Proposition~\ref{onezero} shows that four entries suffice for a common interior target. The tail argument below uses continuity near the phase windows.

\paragraph{Relation to deletion-robust quadrature.}
The continuous depth problem in \cite{A} concerns a uniform parameter on an interval. Here the sites are finite. For one deletion, the free-site minimum in \cite[Theorem 1.1]{B} is $m+3$ for either parity of $m$. On equally spaced sites with a freely chosen target, \cite[Lemma 2.1]{D} proves the same minimum by a two-dimensional kernel construction. The count below is that grid result. We identify the deletion patterns realized by moving windows and give explicit rational weights for the uniform definition in Corollary~\ref{fixed}.

\begin{prop}[One-deletion grid bound applied to windows]\label{onezero}
Let $m,N\ge1$. Suppose $P$ has a zero and each window of $N+1$ entries has at most one zero. A common interior target for $\Phi$ exists exactly when $N+1\ge m+3$. It can then be chosen rationally in terms of $m,N$ alone.
\end{prop}
\begin{proof}
If $P(t_0)=0$, starting at $t_0-zh$ realizes exactly the deletion of $z$ for each $0\le z\le N$. An interior target for these deletions also works for the full grid. Thus this is precisely the one-deletion problem on $j/N$, an affine reparametrization of the grid of \cite{D}. The substitution $x\mapsto ax+b$ with $a\ne0$ acts on moments by an invertible triangular affine map. Hence \cite[Lemma 2.1]{D} gives the lower bound. For completeness, if $N\le m$ a deletion leaves too few sites. If $N=m+1$, deleting either 0 or 2 gives a simplex. The two interior weight vectors, extended by zeros, differ with opposite signs at 0 and 2, impossible in the kernel spanned by $((-1)^j\binom Nj)_j$.

Now let $n=m+2\le N$. On indices $0,\ldots,n$ use the quadratic $f$ and its tangent $\theta_z$ at $z$ given by
\[
 f(j)=n^2+1+j^2,\qquad \theta_z(j)=n^2+1-z^2+2zj .
\]
For a deletion $z$ in this block take weights
\[
 w_j^{(z)}=\binom nj\bigl(f(j)-(-1)^{j-z}\theta_z(j)\bigr).
\]
Since $\theta_z(j)\ge1$ and $f(j)-\theta_z(j)=(j-z)^2$, they vanish exactly at $z$ and are positive elsewhere. For $0\le k\le m$ the correction to the $k$th moment vanishes by the $n$th difference identity applied to $j^k\theta_z(j)$ of degree at most $n-1$. Thus the weights have the same mass and normalized feature mean as $\binom nj f(j)$, which we use when the block is intact. Each supported block has at least $m+1$ distinct sites, so the common rational mean is interior by Vandermonde independence and positivity. Additional sites preserve interiority.
\end{proof}

The hypothesis concerns sampled zeros. Isolated zeros alone do not preclude two hits in a window. For the open-side criterion see also \cite[Section 1]{B}. Related notions include tolerant partitions \cite{MS} and halfspace depth \cite{KSS}. By separation, membership in every single-deletion hull means that every closed halfspace through the target contains at least two sites (Tukey depth at least two). Interiority in every such hull requires at least two sites in each \emph{open} halfspace bounded by a hyperplane through the target.

\section{Recovering the actual period from a modulated signal}
Write $\Delta_h f(t)=f(t+h)-f(t)$.
\begin{theorem}\label{tail}
Let $P$ be continuous and nonconstant with least positive period $T$, and let $D:\R\to\R$ be arbitrary off the observation ray. Suppose $D(t)=a(t)(P(t)+o(1))$ as $t\to+\infty$, where $a>0$ on a ray and $\Delta_h^{m+1}\log a(t)\to0$ for arbitrarily small fixed positive rational steps $h$. Then $(\R;<,+,\cdot,D)$ defines $T\Z$ and $T$ without parameters, with a formula possibly depending on the example.
\end{theorem}
\begin{proof}
Choose such a rational $h$ satisfying \eqref{mesh} and the nonvanishing-interval condition. Fix $N,\mu$ as above. On $0\le j\le N$ write
$\log a(t+jh)=Q_t(j)+o(1)$ with $\deg Q_t\le m$. Indeed the $(m+1)$st differences tend to zero, so interpolation on the first $m+1$ nodes and the difference recurrence give the assertion at every remaining node. The window is fixed. After multiplying by $e^{-Q_t(j)}$ the observed vector is $p(t)+o(1)$. The compact set of phase vectors lies in the open domain of $\Phi$. By continuity and invariance the normalized observations $U_D(t)$ are eventually defined and equal $U(t)+o(1)$ for $U(t)=\Phi(p(t))$.
Thus
\[
 \{s:U_D(t+s)-U_D(t)\to0\}=\Per(U)=T\Z.
\]
A periodic function tending to zero is identically zero. Explicitly, the test is
\[
 \forall\epsilon>0\ \exists t_0\ \forall t>t_0\quad
 \|U_D(t+s)-U_D(t)\|_2^2<\epsilon^2,
\]
where both values must be defined. Their graphs use only field operations, $D$ and rational constants. Take the least positive member. This uses all late windows; it is not an estimator from one sample.
\end{proof}

\paragraph{Scope.}
Convergence of the $m$th difference implies the stated vanishing by subtraction. No decay is required. For instance $D(t)=e^{-t^2}(\sin(2\pi t)+0.4\cos(4\pi t))$ works with $m=2$. The periodic factor changes sign and the envelope ratio tends to zero for every positive shift, outside both earlier propositions in \cite{C}.

\begin{cor}[Two fixed steps]\label{fixed}
In the setting of Theorem~\ref{tail} replace the step assumption by $\Delta_h^{m+1}\log a(t)\to0$ at $h=1,\sqrt2$ and assume either that $P$ is nowhere zero or that, for both steps, every window of $m+3$ entries contains at most one zero. The definitions of $T\Z$ and $T$ can then be chosen uniformly for each $m$.
\end{cor}
\begin{proof}
For nowhere-zero $P$, $N=m+1$ and the uniform feature mean suffice. To obtain a single formula for both cases, use $N=m+2$ throughout. For $m\ge1$ the explicit target of Proposition~\ref{onezero} also works on full support. For $m=0$ use Euclidean normalization. Each overlap then has at least $m+1$ nonzero entries. The proof of Theorem~\ref{tail} identifies each tail test with the period group of its normalized output. At least one step has irrational ratio to $T$, so Theorem~\ref{main} gives $T\Z$ for their intersection. Both steps are parameter-free.
\end{proof}

\begin{cor}[Uniformity with an integer predicate]
Under Theorem~\ref{tail} with the difference assumption at every positive rational step, $T\Z$ and $T$ are uniformly definable for fixed $m$ in $(\R;<,+,\cdot,\Z,D)$.
\end{cor}
\begin{proof}
The integer predicate supplies the indices. The unknown real period still has to be identified from $D$. Require the tail test for all sufficiently small rational $h$ and, for each, all sufficiently large $N$, with barycenter nodes $i/(m+2)$ for $1\le i\le m+1$. Indeed every such test eventually gives the same group. Finite real tuples of variable length can be coded by interleaving binary digits after a semialgebraic bijection to $(0,1)$, using expansions with infinitely many zeros. Digit extraction uses integer arithmetic (including the definable integer powers of two) and integer parts. The same coding expresses finite sums and products by their partial results and natural powers by repeated multiplication.
\end{proof}

\paragraph{Relation to information projection.}
Following the classical projection framework \cite{I}, on the support put $b_j=x_j^2/\sum_i x_i^2$ and $q_j=\Phi(x)_j^2$. The vector $\log(q/b)$ is affine in the features. For any probability vector $w$ on this support with feature mean $\mu$, subtraction therefore gives
\[
 D_{\mathrm{KL}}(w\|b)=D_{\mathrm{KL}}(w\|q)+D_{\mathrm{KL}}(q\|b),\qquad
 D_{\mathrm{KL}}(u\|v)=\sum_{u_j>0}u_j\log(u_j/v_j).
\]
Nonnegativity with equality only at identical probabilities proves uniqueness of the minimizer. The probability vector alone discards signs; these must be supplied to obtain the complete invariant of Section~\ref{signed}.

\section{Stability of the representatives}
Call $(S,\mu)$ admissible if $S\ne\varnothing$ and $\mu\in\Int\conv\{v_j:j\in S\}$, using the unique empty target for $m=0$. On a common support $S$ let $q=\Phi(x)^2$, $r=\Phi(y)^2$ coordinatewise with the same target $\mu$. Write $L$ for evaluations of polynomials of degree at most $m$ on $S$ and
\[
 \delta=\operatorname{dist}_\infty((\log|x_j/y_j|)_{j\in S},L),
 \qquad \tau=\tfrac12\|q-r\|_1.
\]
Since $\log(q/r)-2\log|x/y|\in L$, the distance of $\log(q/r)$ to $L$ is $2\delta$. For constants alone, $4\delta$ is the Hilbert distance of $q,r$, so the next bound specializes to the sharp comparison of Cohen and Fausti \cite{F}. Moment matching permits the larger approximation space.

\begin{theorem}[Sharp bound and fixed-target equality]\label{tv}
We have $\tau\le\tanh\delta$. For fixed admissible $(S,\mu)$, positive equality is possible exactly when $S$ splits into two nonempty sets, each supporting a strictly positive probability with feature mean $\mu$. In that case every $\tau\in(0,1)$ occurs at equality.
\end{theorem}
\begin{proof}
Since $q-r\perp L$, the unhalved Jeffreys divergence satisfies
\[
 J=\langle q-r,\log(q/r)\rangle\le4\delta\tau.
\]
For $\tau>0$ we recall the sharp lower bound (see \cite{S,Gil}). Group by $A=\{j:q_j>r_j\}$ and its complement. With $\beta=r(A)\in(0,1-\tau)$, log-sum gives
\[
 J\ge\tau\log\frac{(\beta+\tau)(1-\beta)}{\beta(1-\beta-\tau)}
 \ge 2\tau\log\frac{1+\tau}{1-\tau}.
\]
The fraction is $1+\tau/[\beta(1-\beta-\tau)]$. Equality throughout forces $\beta=(1-\tau)/2$ and constant likelihood ratio in each group. Thus for probabilities $u,w$ strictly positive on the respective parts and zero elsewhere,
\[
 q=\tfrac{1+\tau}2u+\tfrac{1-\tau}2w,\qquad
 r=\tfrac{1-\tau}2u+\tfrac{1+\tau}2w.
\]
Their common mean forces both component means to be $\mu$. Conversely, use these mixtures and take $x=\sqrt q$, $y=\sqrt r$. They are already normalized and the zero polynomial gives $\delta\le\operatorname{arctanh}\tau$, proving equality by the bound.
\end{proof}

\paragraph{The unique target on $m+2$ sites.}
For $S=\{j_0<\cdots<j_{m+1}\}$, the only target permitting positive equality is the Radon point of the indexed features (for background see \cite{PS}). Indeed, the difference $u-w$ in Theorem~\ref{tv} must lie in the one-dimensional nullspace of the degree-$m$ evaluation matrix with sites as columns. By Lagrange interpolation a spanning vector has entries
\[
 c_i=\prod_{k\ne i}(j_i-j_k)^{-1}.
\]
Its signs alternate. The positive and negative parts have equal mass, so normalizing each gives the unique pair up to exchange. Their common mean lies in the interior since their average is positive on every site and the features affinely span $\R^m$. This includes $m=0$ with two labeled sites and no moments.

On $0,\dots,m+1$, use the binomial law with parameters $m+1,1/2$ conditioned separately on even and odd indices. The two laws have equal moments through degree $m$ by the vanishing $(m+1)$st difference. This realizes equality at one rational target independent of $\tau$ for each degree.

\begin{prop}[Optimal envelope for a specified target]
For fixed admissible $(S,\mu)$, the supremum of $\tau$ subject to $\delta\le d$ is a semialgebraic function of $z=e^{2d}\ge1$ with $\mu$ as parameters (parameter-free for rational $\mu$). It is determined by the following finite optimization over positive probabilities $q,r$ of mean $\mu$ and positive $a_0,\dots,a_m$:
\[
 \sup \tfrac12\|q-r\|_1,\qquad
 z^{-1}r_j a_0\prod_{\ell=1}^m a_\ell^{j^\ell}
 \le q_j\le z r_j a_0\prod_{\ell=1}^m a_\ell^{j^\ell}\quad(j\in S).
\]
\end{prop}
\begin{proof}
Best approximation in $L$ exists by finite dimensionality. Exponentiating the residual inequalities gives exactly the constraints. Conversely, every feasible pair occurs by taking square roots. The least upper bound is first-order over the real field, so quantifier elimination applies. Attainment on the open support stratum is a separate issue.
\end{proof}

\begin{cor}[When the supremum is sharp]\label{sup}
For $d>0$ the supremum is $\tanh d$ exactly when there exist two probabilities of mean $\mu$ with disjoint supports contained in $S$. Their union may be a proper subset of $S$.
\end{cor}
\begin{proof}
For necessity take a maximizing sequence and pass to convergent subsequences of both probabilities. The limiting total variation is $\tanh d$. Lower semicontinuity of $J$ follows termwise from nonnegativity, extending each summand by zero at $(0,0)$ and infinity when just one argument vanishes. Hence the limit has common support and $J\le4d\tanh d$. Equality in the lower bound in Theorem~\ref{tv} gives the required split on that support.

Conversely, form the equality mixtures on the two supports at $\tau=\tanh d$, then mix each with the same strictly positive feasible probability on $S$ in proportion $\epsilon>0$. The coordinate ratios stay between $e^{-2d}$ and $e^{2d}$, so the distance constraint holds, and the variation tends to $\tanh d$ as $\epsilon\downarrow0$.
\end{proof}

For example, take $m=2$, $N=4$, full support and $\mu=(3/8,3/16)$. In unscaled indices the mean and variance are $3/2$ and $3/4$. The pairs $\{0,2\}$ and $\{1,3\}$ realize these moments with weights $(1/4,3/4)$ and $(3/4,1/4)$. Their chords cross in the interior, so the target is admissible. The supremum is sharp but unattained for $d>0$. Indeed a full partition must have sizes two and three. The two-site part must satisfy $(3/2-a)(b-3/2)=3/4$ for its indices $a<b$, leaving only the two pairs above. On the remaining triple, uniqueness of the moment weights forces weight zero at index four.

\paragraph{A strict gap.}
For $m=1$, $N=2$, full support and mean index $\xi=2\mu\in(0,2)$, write
\[
 \pi(x)=((2-\xi-x)/2,x,(\xi-x)/2),\quad 0<x<\min(\xi,2-\xi).
\]
The variation between $\pi(x)$ and $\pi(y)$ is $|x-y|$. Every fixed pair has finite log-distance, so the optimal bound tends to $\min(\xi,2-\xi)$ as $d\to\infty$. For $\xi\ne1$ the bound is strictly below $\tanh d$ at every $d>0$ by Corollary~\ref{sup}, since disjoint supports would require a singleton of mean $\xi$.

\begin{prop}[Absolute errors across support changes]
Let $\mathcal K$ be a compact set in the domain of $\Phi$. For some $\epsilon>0$ the closed $\epsilon$-neighborhood $B$ of $\mathcal K$ lies in that domain. Write $\Phi_j(z)=\lambda_j(z)z_j$ with the positive multipliers above and put $C=\max_{z\in B,j}\lambda_j(z)$. If $x\in\mathcal K$ and $\|y-x\|_2\le\epsilon$, then
\[
 \tfrac12\|\Phi(y)^2-\Phi(x)^2\|_1\le
 \|\Phi(y)-\Phi(x)\|_2\le C\|y-x\|_2 .
\]
\end{prop}
\begin{proof}
The multipliers are smooth by the implicit function argument. At $z$ write $p=\Phi(z)$. Differentiation in direction $u$ gives $\Phi'(z)u=\lambda(z)u+p\,l$ with coordinatewise products and $l$ polynomial of degree at most $m$ in the index, by logarithmic differentiation of the multipliers. Differentiating the constraints shows that the derivative is orthogonal to every such $p\,l$. It is therefore the orthogonal projection of $\lambda(z)u$ onto the orthogonal complement of this space, even at zero coordinates. Integrate along the segment and use Cauchy--Schwarz on the difference of squares.
\end{proof}

The estimate includes sign changes. Taking $x,-x$ separates the signed outputs but leaves their squares equal. To see the obstruction for both quantities, fix distinct positive probability vectors $q,r$ of the same prescribed moments whenever available (for example the binomial mixtures above). For $x=\alpha\sqrt q$, $y=\alpha\sqrt r$ and $\alpha\downarrow0$, the input distance vanishes while both output distances stay strictly positive. Thus a global modulus tending to zero cannot hold in general. For a continuous periodic representative $U$ with exact group $T\Z$, an approximation within uniform error $e$ admitting period $s$ gives $\|U(\cdot+s)-U\|_\infty\le2e$. Excluding shifts at distance at least $\rho$ from $T\Z$ requires a separation estimate, for instance that the minimum of this norm on $[\rho,T-\rho]$ exceeds $2e$ for $0<\rho\le T/2$.

\appendix
\section*{Appendix A. Shift-invariant amplitude spaces}
\addcontentsline{toc}{section}{Appendix A. Shift-invariant amplitude spaces}
\setcounter{section}{1}\setcounter{theorem}{0}
For polynomials the shift has only eigenvalue one. We isolate the spectral condition behind the argument for nowhere-zero inputs. For the classical translation-invariant background see \cite{AK}.

\begin{prop}[Shift-invariant sequence spaces]
Let $W\subset\R^\Z$ be finite dimensional, invariant under the bilateral shift $Bf(j)=f(j+1)$, and contain constants. Write $k=\dim W$. For windows of length at least $k+1$, the restriction space has a rational basis exactly when the characteristic polynomial of $B|_W$ has rational coefficients. With nowhere-zero inputs and $N\ge k$, equivalence by exponentials of restrictions of $W$ yields the orbit proportionality conclusion of Theorem~\ref{main} for all continuous periodic inputs and all steps exactly when the only unit-modulus eigenvalue is $1$.
\end{prop}
\begin{proof}
Cayley--Hamilton gives an invertible order-$k$ recurrence. The first $k$ coordinates determine the sequence, hence are free by dimension. The next coordinate records precisely the recurrence coefficients, proving the rationality assertion by projection and iteration. Adjacent overlaps determine the same global sequence in $W$ by shift invariance and uniqueness from $k$ successive values. The log-ratio is bounded on $\Z$ since $|P|$ is bounded away from zero. Its translates form a bounded set in $W$ by the coordinate description. Jordan form leaves only linear combinations of eigenvectors with unit-modulus eigenvalues, hence constants under the stated condition.

Conversely, for an eigenvalue $e^{2\pi\ii\alpha}\ne1$, $0<\alpha<1$, the complexified space contains the corresponding geometric sequence. Take $P(t)=\exp(\cos 2\pi t)$ and $h=\alpha$. All windows are equivalent to ones by taking real parts of complex multiples of that sequence. The shift $1/2$ gives a nonconstant log-ratio along the orbit of zero.
\end{proof}

\paragraph{AI assistance.}
OpenAI ChatGPT (GPT-6.3 Astra) developed the proofs and drafted and revised the manuscript. Anthropic Claude Opus 5.6 and Google Gemini 3.1 Pro reviewed earlier drafts. Claude's suggestions informed the orbit maximum formula, the two-step argument, the invariant on all supports, the one-deletion construction, the mesh example with fine steps, and the equality and strict-gap examples. Gemini's reviews informed the discussion of the envelope assumptions, the literature review and the choice of notation.

\clearpage\phantomsection

\end{document}